\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.06in,top=1.03in,bottom=1.04in,headheight=15pt,headsep=15pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,graphicx,xcolor,fancyhdr}
\definecolor{ink}{HTML}{172E3D}
\definecolor{accent}{HTML}{155E67}
\definecolor{slate}{HTML}{445C69}
\usepackage[colorlinks=true,linkcolor=accent,urlcolor=accent,citecolor=accent]{hyperref}
\hypersetup{pdftitle={The sharp cut bound for fair EF1 necklace splitting among three recipients},
 pdfauthor={Joshua Wicoff},pdfsubject={A counterexample to Conjecture 1.2 of Alon, Grabarz, Grytczuk and Wieclawska},
 pdfkeywords={necklace splitting, fair division, EF1, discrete geometry}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{11pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\aftd}{https://rainwangphy.github.io/aftd-platform/blog/2026-12-30-op-3243/}
\newcommand{\alon}{https://arxiv.org/pdf/2612.09956v1}
\newcommand{\repo}{https://github.com/rainwangphy/aftd-platform/blob/564e73c8791b2eeea370df911f515f52d3ea8846/lean/AFTD/Kb/GameTheoryEconomics/FairEf1NecklaceThreeOneExtra.lean}
\begin{document}
\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink} The sharp cut bound for fair EF1 necklace\\[3pt] splitting among three recipients\par}
\vspace{5pt}
{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\par}
{\small \href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\vspace{2pt}

\begingroup\small
\lead{Abstract}Seven cuts are necessary and sufficient in the worst case for a fair EF1 split of an open two-colour necklace among three recipients. We disprove Conjecture~1.2 of Alon, Grabarz, Grytczuk and Wi\k{e}c\l{}awska by exhibiting a necklace of 18 red and 18 blue beads for which every fair split with at most six cuts violates envy-freeness up to one bead. For every \(k\ge2\) we construct \(k\)-colour examples requiring \(2k+3\) cuts, even with distinct positive integer values. Together with AFTD's upper bound, this determines the exact worst-case minimum for three recipients.
\par\endgroup

\sect{1}{The question and a 36-bead counterexample}
The beads lie on a line. A split gives each whole bead to one recipient and incurs one \emph{cut} whenever consecutive beads have different owners. The two ends are never compared. A split is \emph{fair} if each recipient gets the same number of beads of each colour. Everyone uses the same nonnegative bead values, added within each bundle.

Write \(V(B)\) for the total value of a bundle and \(M(B)\) for its largest bead value, with \(M(\varnothing)=0\). Envy-freeness up to one bead (EF1) means that after a largest bead is removed from any bundle, the remaining value cannot exceed the original total of any bundle. Equivalently,
\[
   \max_j \{V(B_j)-M(B_j)\}\ \le\ \min_i V(B_i).
\]
Alon et al.\ \href{\alon}{[1, Definition 1.1 and Conjecture 1.2]} ask whether \((t-1)(k+1)\) cuts always suffice for a fair EF1 split among \(t\) recipients when each of the \(k\) colour counts is divisible by \(t\). For \(t=3\) and \(k=2\) this gives six. Their Theorem~3.3 shows that six can be necessary. Theorem~4 of \href{\aftd}{AFTD [2]} shows that seven suffice. The example below proves that seven is sharp.

\begin{center}
\includegraphics[width=\linewidth]{example.pdf}\par
\raggedright\small
\textbf{Figure 1.} Each \(H\) is worth 50. Other entries give the bead values directly. The bottom row gives a fair EF1 split with cuts after positions \(3,9,11,17,24,25,31\). Beads 18 and 19 have different colours but the same owner.
\end{center}

Each owner receives six beads of each colour. In the order \(X,Y,Z\), the totals are \(222,212,260\) and the values after one removal are \(172,162,210\). Thus \(210<212\). In particular this split satisfies EF1 with room to spare.

Each of the thirteen beads worth 50 outweighs all the smaller beads combined. EF1 forces their counts to differ by at most one. Together with the colour quotas, this forces all six cuts inside four separate blocks, leaving too little freedom to divide the remaining value.

\newpage
\sect{2}{A family with two colours}
\lead{Theorem 1}For any integers \(r,b\ge 6\), there is a necklace of \(3r\) red beads followed by \(3b\) blue beads for which the minimum number of cuts in a fair EF1 split among three recipients is seven.

\lead{Construction}Use five consecutive blocks in the order shown. Every bead in \(C,D,E\) has value 50. We call these thirteen beads \emph{high}. Block \(D\) is a single red bead.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}lccccc@{}}
\toprule
Block & \(C\) & \(P\) & \(D\) & \(Q\) & \(E\) \\
\midrule
Colour & red & red & red & blue & blue \\
Length & \(6\) & \(3r-7\) & \(1\) & \(3b-6\) & \(6\) \\
\bottomrule
\end{tabular*}
\end{center}

Read each of \(P,Q\) \emph{from its outside end towards \(D\)}. Thus \(P\) is read from left to right and \(Q\) from right to left. Use quota \(q=r\) for \(P\) and \(q=b\) for \(Q\). In a block of length \(n\) put the following values at the indicated local positions, numbering from 1. All other values in the block are zero.
\[
\begin{array}{c|cccc}
\text{Position} & q-2 & 2q-4 & 2q-3 & n\\
\hline
\text{Value} & 12 & 1 & 8 & 1
\end{array}
\]
The four positions are strictly increasing since \(q\ge6\) and \(n\ge 3q-7\). Taking \(r=b=6\) recovers Figure~1.

\lead{Seven cuts suffice}In physical left-to-right order use the word
\[
   X^3\, Y^r\, X^{r-4}\, Z^r\, X^{b+1}\, Z^{b-5}\, Y^b\, Z^5,
\]
where exponents are run lengths. All eight runs are nonempty. The fifth consists of \(D\) and the first \(b\) blue beads. The red counts are \(3+(r-4)+1,r,r\) and the blue counts are \(b,b,(b-5)+5\).

The high counts are \(4,4,5\). Within \(P\) the runs have owners \(Y,X,Z\) and lengths \(r-3,r-4,r\), so \(X\) receives 12 and \(Z\) receives \(1+8+1=10\). Within \(Q\), reading inwards, the runs have owners \(Y,Z,X\) and lengths \(b-1,b-5,b\). Here \(Y\) receives 12 and \(X\) receives 10. The totals and residuals are therefore exactly those of Figure~1.

\lead{What EF1 forces}Let \(h_i\) be the number of high beads of recipient \(i\) and \(L_i\) the value of their remaining beads. The total of all lower values is 44. If one recipient has \(m\) high beads and another at least \(m+2\), the first has value at most \(50m+44\), while the second retains at least \(50(m+1)\) after one removal. This violates EF1.

Consequently the high counts are \(4,4,5\). Write \(F\) for the recipient of five. Call the value left after removing a largest bead the \emph{residual}. Each of the other two recipients retains at most \(150+44<200\) after one removal. The residual of \(F\) is \(200+L_F\), and the other totals are \(200+L_i\). Thus EF1 is equivalent to
\begin{equation}
   L_F\le L_i\qquad\text{for both }i\ne F.
\end{equation}
\newpage
\sect{3}{Why six cuts fail}
Suppose a fair EF1 split uses at most six cuts. Every recipient needs at least six beads of each colour and has at most five high beads. All three recipients must therefore occur in both \(P\) and \(Q\). Also, \(C\) and \(E\) each contain six high beads, so each must have at least two owners. These requirements force at least
\[
     1+2+2+1=6
\]
cuts strictly inside \(C,P,Q,E\), respectively. Equality leaves no cut at any of the four block boundaries. In particular, \(P\) and \(Q\) each have exactly three runs with distinct owners, and the last run on each inward reading belongs to the owner \(d\) of \(D\).

Each of \(C,E\) has exactly two owners. Their union contains all three recipients, since \(D\) alone cannot supply four high beads. Call the shared owner \(Y\), the owner unique to \(C\) among these ends \(X\), and the one unique to \(E\) among the ends \(Z\).

\lead{Reading one side}On either side write \(T\) for its exclusive end owner and \(U\) for the opposite exclusive owner. Hence \((T,U)=(X,Z)\) on the red side and \((Z,X)\) on the blue side. Put \(\delta=1\) if \(T=F\) and 0 otherwise. The neighbouring end block contains
\[
       4+\delta-\mathbf 1_{\{d=T\}}
\]
high beads of \(T\), since the only other high bead available to \(T\) is \(D\). The rest of the six belong to \(Y\).

The first inward run belongs to \(T\) or \(Y\) because the boundary is uncut. Its owner cannot be \(d\), who owns the last run. The first two owners differ from \(d\), so each needs exactly \(q\) minus its count in the neighbouring end. Let \(e_d\) be the number of beads of \(d\) in that end block. The last run has length \(q-e_d-1\) in \(P\) and \(q-e_d\) in \(Q\), because \(D\) is red. The table gives the contributions of the four marked beads on the chosen side.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccllc@{}}
\toprule
\(d\)&\(\delta\)&Inward order & First two lengths & Values to \((T,Y,U)\)\\
\midrule
\(T\)&0&\(YUT\)&\(q-3,\ q\)&\((1,0,21)\)\\
\(T\)&1&\(YUT\)&\(q-2,\ q\)&\((1,12,9)\)\\
\(U\)&either&\(YTU\) or \(TYU\)&\(Y\colon q-2+\delta,\ T\colon q-4-\delta\)&\((0,12,10)\)\\
\(Y\)&0&\(TUY\)&\(q-4,\ q\)&\((0,9,13)\)\\
\(Y\)&1&\(TUY\)&\(q-5,\ q\)&\((0,10,12)\)\\
\bottomrule
\end{tabular*}
\end{center}

For \(d=T\), the middle run ends at \(2q-3+\delta\). It contains \(2q-4\) and \(2q-3\), worth 1 and 8. It also contains the 12 at \(q-2\) exactly when \(\delta=0\). The final 1 goes to \(T\).

For \(d=U\), the first two runs together end at \(2q-6\). In either order \(Y\) covers \(q-2\), because its length is at least \(q-2\) and \(T\)'s is at most \(q-4\). The last three marks go to \(U\).

For \(d=Y\), the middle run includes \(q-2\) and ends at \(2q-4-\delta\). It gets 12 and, just when \(\delta=0\), one more. The other marks go to \(Y\).

In particular there are two pairs of inward orders when \(d=X\), two when \(d=Z\), and one when \(d=Y\). For each pair the choice of \(F\) fixes every length.

\newpage
\setlength{\parskip}{3.5pt plus .5pt minus .5pt}
\lead{Combining the two sides}If \(d=X\) or \(d=Z\), start on the side where \(d=T\). On the opposite side \(T,U\) exchange roles, giving the contribution \((10,12,0)\) in the original order \((T,Y,U)\). Adding both sides gives
\[
  (L_T,L_Y,L_U)=
  \begin{cases}
  (11,12,21)&\text{if } F\ne T,\\
  (11,24,9)&\text{if } F=T.
  \end{cases}
\]
In the first row either possible \(F\) exceeds \(T\) in lower value. In the second, \(T\) exceeds \(U\). Both contradict (1).

If \(d=Y\), the last two rows of the table give \((L_X,L_Y,L_Z)=(13,18,13)\) when \(F=Y\). Otherwise choose \(T=F\). In the order \((T,Y,U)\) the sum is
\((0,10,12)+(13,9,0)=(13,19,12)\).
Again \(F\) exceeds another recipient in lower value. This proves Theorem~1.\fin

\sect{4}{More colours and distinct positive values}
\lead{Theorem 2}For every \(k\ge2\), there are open necklaces with \(k\) colours and pairwise distinct positive integer values whose minimum number of cuts for a fair EF1 split among three recipients is \(2k+3\).

\lead{Proof}Append \(k-2\) triples to the example in Figure~1, each consisting of three zero-valued beads of its own new colour. Fairness gives one bead of each triple to each recipient, forcing two cuts inside each triple. Restricting the split to the original beads preserves fairness and EF1, since neither totals nor maxima change. Thus at least \(7+2(k-2)=2k+3\) cuts are necessary. Attain this number by extending the split in Figure~1, starting each triple with the preceding last owner and giving its other two beads to the other two recipients.

For any fair split with fewer cuts, some EF1 comparison fails by at least one, by integrality. In the displayed split all comparisons have slack at least two. Each residual is the minimum of the sums obtained by deleting one bead. Changing the bead values changes this minimum by at most the sum of the absolute changes in its own bundle. For distinct bundles, a comparison thus changes by at most the total absolute change over the line. Self-comparisons always hold.

Write \(N\) for the number of beads. Add \(i/N^2\) to the original value \(v_i\) at position \(i\), starting at 1. The total change is \((N+1)/(2N)<1\), so both conclusions persist. Multiplying by \(N^2\) gives positive integers \(N^2v_i+i\), which have distinct residues modulo \(N^2\).\fin

\lead{Sharpness}For three recipients, Theorem~4 of \href{\aftd}{AFTD [2]} gives an upper bound of \(2(k+1)+1\) cuts whenever every colour count is divisible by three. Together with Theorem~2 this makes \(2k+3\) the exact worst-case minimum for such necklaces for every \(k\ge2\). Only this universal conclusion uses the external upper bound.

\begingroup\linespread{1.00}\small
\lead{Formal verification}On 31 December 2026, AFTD \href{https://rainwangphy.github.io/aftd-platform/d/ef1_necklace_three_lower_bound/}{verified in Lean~4} the \(2k+3\) lower bound for \(k\ge2\) using Figure~1 and the zero-valued triples (\href{https://github.com/rainwangphy/aftd-platform/blob/400d20fc5adb7dc1ea5bab989baab49fae95d749/lean/AFTD/Kb/GameTheoryEconomics/Ef1NecklaceThreeLowerBound.lean}{source 400d20f}). This covers \(r=b=6\) in Theorem~1. The full family and the distinct-value refinement in Theorem~2 remain paper proofs.

\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the construction, proof, internal checks and manuscript. The proof has not been independently verified by a human.

\textbf{References}\par
\hangindent=19pt\hangafter=1
[1]\quad N. Alon, Z. Grabarz, J. Grytczuk and M. Wi\k{e}c\l{}awska. \emph{Fair splitting of necklaces with valued beads}. \href{\alon}{arXiv:2612.09956v1}, 6 December 2026, pp.~2, 8--9.

\hangindent=19pt\hangafter=1
[2]\quad AFTD. \emph{\href{\aftd}{Fair EF1 splitting of necklaces with valued beads: one color for every number of recipients, and bounded extra cuts}}. OP-3243, 30 December 2026, \S 3, Theorem~4. \href{\repo}{Lean source at revision 564e73c}.
\par\endgroup
\end{document}